\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage[a4paper,textwidth=152mm,hcentering,top=26mm,bottom=28mm,headsep=6mm]{geometry}
\usepackage{microtype}
\AtBeginDocument{\begingroup\footnotesize\fontencoding{OT1}\selectfont\endgroup}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A Banach space uniformly homeomorphic to c0 with no subspace isomorphic to c0},
 pdfauthor={Samir Hamad},
 pdfsubject={The uniform classification of Banach spaces},
 pdfkeywords={uniform homeomorphism, c0, Bourgain--Delbaen spaces}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\D}{\mathbb D}
\newcommand{\id}{\mathrm{Id}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\uh}{\simeq_{\mathrm u}}
\newcommand{\fin}{\mathrm{fin}}
\newcommand{\G}{\Gamma}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\age}{age}

\title[A Banach space uniformly homeomorphic to $c_0$]
{A Banach space uniformly homeomorphic to $c_0$\\
with no subspace isomorphic to $c_0$}

\author{Samir Hamad}
\email{hamad@math.uni-kiel.de}
\date{13 December 2026}


\begin{document}
\begin{abstract}
We propose a proof that there is a separable Banach space uniformly
homeomorphic to $c_0$ which contains no subspace isomorphic to $c_0$.
We construct a one-parameter family of spaces of Bourgain--Delbaen
type. At one endpoint the coefficient map is an isomorphism onto
$c_0$. At the other a blocking argument rules out every copy of $c_0$.
Averaging over decompositions into successive blocks gives a vector
field with modulus $Ct\log(e/t)$ at small distances, uniformly in
the dimension and the distance from the origin. Its flow yields
the required uniform homeomorphism.
\end{abstract}
\maketitle

\section{Introduction}

We write $X\uh Y$ if there is a bijection from $X$ onto $Y$ such
that both the map and its inverse are uniformly continuous, and
$X\cong Y$ if $X$ and $Y$ are linearly isomorphic. A copy of a
Banach space will always mean a linearly isomorphic copy.

Johnson, Lindenstrauss and Schechtman asked whether $c_0$ is
determined by its uniform structure \cite[Section~8, Problem~1(b)]{JLS}.
In other words, does $X\uh c_0$ imply $X\cong c_0$ for every Banach
space $X$? See also \cite[Chapter~12, Open Problem~7]{Fabian}
and \cite[Problem~17]{BL}.
For bi-Lipschitz homeomorphisms the answer is affirmative by a theorem
of Godefroy, Kalton and Lancien \cite[Theorem~2.2]{GKL00}.
For uniform homeomorphisms we obtain the following result.

\begin{theorem}\label{thm:main}
There is a separable real Banach space $X$ such that $X\uh c_0$
and $X$ contains no copy of $c_0$.
\end{theorem}

Godefroy, Kalton and Lancien proved that $X\uh c_0$ implies both
$X^*\cong\ell_1$ and summability of the Szlenk index of $X$.
They also proved that $X\cong c_0$ if the uniform distance from $X$
to $c_0$ is sufficiently small \cite[Theorems~5.6 and~5.7]{GKL01}.
Argyros, Gasparis and Motakis constructed an asymptotic $c_0$ space
with dual isomorphic to $\ell_1$ containing no copy of $c_0$
\cite[Section~5]{AGM}. As observed by Causey
\cite[Corollary~4.2]{Causey}, this space has summable Szlenk index.
Thus the two necessary conditions alone do not characterize $c_0$.

We modify the averaging rules of \cite{AGM} and let the coefficient
of the averages vary from $0$ to $3/2$. The finite-dimensional
spaces of initial coordinates are the same for all parameters.
The difficulty is that extending the same initial coordinates at
a new parameter gives maps which need not agree as the initial
segment increases.

We use a different initial segment for each of several successive
blocks of the given vector. The points at which we cut the vector
are chosen according to the norms of its remainders. Averaging over
the thresholds for these norms and differentiating in the new
parameter gives a vector field. The key estimate is
Lemma~\ref{lem:motion}. By grouping the changes of cuts across
all scales we obtain a single logarithmic factor in the modulus
of continuity. A second such factor would make the reciprocal
of the modulus integrable at zero, and the uniqueness argument
in Section~\ref{sec:flow} would no longer apply.

We use complex scalars for the analytic estimates and real scalars
for the spaces to be compared. All logarithms are natural.

\section{Compatible families of extensions}\label{sec:setup}

Let $\G=\bigcup_{q\geq0}\G_q$, where the $\G_q$ are increasing
finite sets, $\G_{-1}=\varnothing$, and $\G$ is countably infinite.
Put $\Delta_q=\G_q\setminus\G_{q-1}$ and say that a coordinate in
$\Delta_q$ has rank $q$. Write $r_q$ for restriction to $\G_q$.
Set
\[
  \D=\{z\in\C:|z|<2\},\qquad S=[0,3/2].
\]
For $q\geq0$ let the bounded linear operators
\[
 E_q^z:\ell_\infty(\G_q;\C)\longrightarrow\ell_\infty(\G;\C)
\]
depend analytically on $z\in\D$ in operator norm. We assume that the
extensions preserve real vectors for real parameters, and that
\begin{equation}\label{eq:compat}
 r_q E_q^z=\id,\qquad P_q^z=E_q^z r_q,\qquad
 P_i^zP_j^z=P_{\min(i,j)}^z,\qquad \norm{E_q^z}\leq2 .
\end{equation}
Set $P_{-1}^z=0$ and $Q_q^z=\id-P_q^z$ for $q\geq-1$, so that
$Q_{-1}^z=\id$. Write
$P_{(a,b]}^z=P_b^z-P_a^z$ for integers $-1\leq a\leq b$.
We use the same notation $P_I^z$ for the projection associated with
a finite integer interval $I$, with $P_\varnothing^z=0$.

For $s\in S$, let
\[
 X_s^\fin=\bigcup_{q\geq0}E_q^s\ell_\infty(\G_q;\R),
 \qquad X_s=\overline{X_s^\fin}\subseteq\ell_\infty(\G;\R).
\]
The ranges in the union are nested by \eqref{eq:compat}.
In particular $P_q^s x\to x$ in norm for all $x\in X_s$.
A $z$-block on $(a,b]$ is a vector in $\ran P_{(a,b]}^z$.
Equivalently it is fixed by $P_b^z$ and vanishes on $\G_a$.
Here and below, block intervals refer to these projections.
A block can have nonzero ambient coordinates of rank greater than $b$.

We assume the following uniform block estimate for some $A\geq1$.
For every $z\in\D$, $m\geq1$, and $z$-blocks $v_i$ on intervals
$(a_i,b_i]$ satisfying
\[
 m\leq a_1<b_1\leq a_2<b_2\leq\cdots\leq a_m<b_m ,
\]
we have
\begin{equation}\label{eq:block}
 \left\|\sum_{i=1}^m v_i\right\|
 \leq A\max_{1\leq i\leq m}\norm{v_i}.
\end{equation}
The same bound holds for a shorter list starting after rank $m$.

\begin{theorem}[Uniform transport]\label{thm:transport}
Let $(E_q^z)$ be a family of analytic extensions as above, satisfying
\eqref{eq:compat} and \eqref{eq:block}.
For $s,t\in S$ and any fixed integer $L\geq0$ there is a uniform
homeomorphism $\Phi_{s,t}:X_s\to X_t$ fixing zero and satisfying
\[
 r_L\Phi_{s,t}(x)=r_L x\qquad(x\in X_s).
\]
The map and its inverse have a common H\"older modulus at sufficiently
small distances, with constants depending only on $A$.
\end{theorem}

For any $s,z$ in the parameter disk, restriction to $\G_b$ gives
\begin{equation}\label{eq:mixed}
 P_b^z P_b^s=P_b^z,\qquad
 P_b^z(P_b^s-P_a^s)=P_b^z Q_a^s \quad(a\leq b).
\end{equation}
In particular, $P_b^z Q_a^s y$ is a $z$-block on $(a,b]$ for every
ambient vector $y$.

\begin{lemma}\label{lem:batch}
Suppose $K\geq1$ nonempty successive integer intervals start after rank
$M\geq1$. In their natural order put the first $M$ in one group, the
next $2M$ in a second group, the next $4M$ in a third group, and so
on, allowing the last group to be shorter. A group of capacity
$B=2^j M$ has at most $B$ members and starts after rank $B$.
The number of groups is at most
$C(1+\log^+(K/M))$, where $\log^+ u=\max(0,\log u)$.
Consequently, a sum of $z$-blocks on these intervals, each of norm
at most $D$, has norm at most
\[
 CA D(1+\log^+(K/M)).
\]
\end{lemma}

\begin{proof}
Before a group of capacity $B$, the preceding groups have used
$B-M$ distinct ranks or more. Apply \eqref{eq:block} within each
group and add the bounds. The stated count follows from the
geometric progression of the capacities.
\end{proof}

Throughout the proof of Theorem~\ref{thm:transport}, $C$ denotes a
positive constant that may change from line to line and depends at
most on $A$. All ambient norms are supremum norms.

\section{Averaging over cuts}\label{sec:cuts}

Fix $L\geq0$. For fixed $s\in S$ and $z\in\D$ abbreviate
\[
 P_i=P_i^s,\qquad Q_i=Q_i^s,\qquad U_i=P_i^z .
\]
Let $\mathcal P$ be a nondecreasing list of integers
$-1=b_0<b_1\leq\cdots\leq b_k=q$. Define
\begin{equation}\label{eq:transport}
 W_z(v;\mathcal P)
 =\sum_{i=1}^k U_{b_i}(P_{b_i}-P_{b_{i-1}})v
 =\sum_{i=1}^k U_{b_i}Q_{b_{i-1}}v .
\end{equation}
This map is linear for a fixed list. Repeated entries contribute zero.
For $z=s$ the sum telescopes to $P_q v$.

For $x\in X_s^\fin$ choose $q$ such that
\begin{equation}\label{eq:chart}
 x=P_qx,\qquad q>\max\{L,2(1+\norm{x})\}.
\end{equation}
Let $\lambda$ be uniform on $[1,2]$, and take the first cut to be
\begin{equation}\label{eq:M}
 M=M(x,\lambda)=\max\{L,\lfloor\lambda(1+\norm{x})\rfloor\}.
\end{equation}
Given $M$, define for $v=P_qv$ and $t>0$
\[
 f_v(t)=\min\{m\in\{M,\ldots,q\}:\norm{Q_m v}\leq t\}.
\]
It is nonincreasing in $t$, whether or not the remainders decrease
in $m$. Let $\mathcal T=\{4^j:j\in\mathbb Z\}$. Independently of
$\lambda$ and of each other, choose $t_T$ uniformly on $[T,2T]$
for $T\in\mathcal T$. After $M$, use the cuts $f_x(t_T)$ in order
of decreasing $T$, and end with the cut $q$. Denote the list by
$\mathcal P_x$.

There are only finitely many distinct entries. For $T\geq3\norm{x}$
the cut is $M$. For sufficiently small $T$ it is the first $m\geq M$
with $Q_mx=0$, since the set of positive remainders up to $q$ is
finite. Thus \eqref{eq:transport} applies after removing repetitions.
Increasing $q$ has no effect on $W_z(x;\mathcal P_x)$, since the
additional terminal interval acts on a zero remainder.

Define
\begin{equation}\label{eq:field}
 F_{s,z}(x)=\E W_z(x;\mathcal P_x),\qquad
 V_s(x)=\left.\frac{\partial}{\partial z} F_{s,z}(x)\right|_{z=s}.
\end{equation}
For fixed $s,x,q$ the expectation is a finite convex combination
of analytic functions of $z$, with the probabilities independent
of $z$. In particular $V_s(x)$ is real, $F_{s,s}(x)=x$, and
\begin{equation}\label{eq:head}
 r_L F_{s,z}(x)=r_L x,\qquad r_L V_s(x)=0 .
\end{equation}
Indeed, the first term agrees with $x$ on $\G_M$, and all later
terms vanish there.

\begin{lemma}\label{lem:growth}
Uniformly over the choices of the cuts and $z\in\D$,
\begin{equation}\label{eq:Wgrowth}
 \norm{W_z(x;\mathcal P_x)}\leq C\norm{x}.
\end{equation}
If one retains all levels $T\geq T_0$ for $T_0\in\mathcal T$ and
then goes directly to $q$, the change in the sum has norm at most
$CT_0$. Moreover, $\norm{V_s(x)}\leq C\norm{x}$.
\end{lemma}

\begin{proof}
The first term has norm at most $2\norm{x}$. At level $T$ the
preceding cut $a=f_x(t_{4T})$ satisfies $\norm{Q_a x}\leq8T$.
Hence the term at level $T$ has norm at most $16T$. All levels
$T\geq3\norm{x}$ give zero after the first cut. Summing the
geometric series gives \eqref{eq:Wgrowth}. At a truncation the
terminal term has norm at most $4T_0$, and the discarded terms
have total norm at most $16\sum_{T<T_0}T$. For the derivative use
Cauchy's estimate on $|z-s|=1/4$. The same argument bounds the
effect of truncation on the derivative by $CT_0$.
\end{proof}

\section{The logarithmic modulus}\label{sec:modulus}

\begin{lemma}\label{lem:motion}
For $s\in S$, $x,y\in X_s^\fin$ and
$0<\delta=\norm{x-y}\leq1/16$, one has
\begin{equation}\label{eq:log}
 \sup_{z\in\D}\norm{F_{s,z}(x)-F_{s,z}(y)}
 \leq C\delta\log(e/\delta).
\end{equation}
Consequently $\norm{V_s(x)-V_s(y)}\leq C\delta\log(e/\delta)$.
\end{lemma}

\begin{proof}
Use a common $q$ satisfying \eqref{eq:chart} for both vectors, and put
$R=1+\max\{\norm{x},\norm{y}\}$. Fix $z\in\D$. The constants below
are independent of $R$, $q$ and $z$.

\smallskip
\noindent\textit{The initial rank.}
Before taking the integer part and the maximum in \eqref{eq:M},
the laws are uniform on $[a,2a]$ and $[b,2b]$, where
$a=1+\norm{x}$ and $b=1+\norm{y}$. Their densities differ in
$L_1$ by $4|a-b|/R$. Indeed, if $a\leq b=R$, their common
mass is $(2a-b)/b$ since $b-a\leq1/16$ and $a\geq1$.
Applying the same measurable function to both laws can only decrease
total variation.
Sum first against the common mass of the discrete laws, taking the
smaller probability at each integer. By \eqref{eq:Wgrowth}, the
remaining two sums have total norm at most $C\delta$.
It suffices to prove the estimate for a common fixed value of $M$
in this overlap. Such an $M$ satisfies
$M\geq\lfloor R\rfloor\geq R/2$.
Conditioning on $M$ leaves the independent threshold laws unchanged.

\smallskip
\noindent\textit{Truncation and the fixed list.}
Take $T_-$ and $T_+$ to be the least powers of four which are at
least $20\delta$ and $3R$, respectively. Keep the entries $M$,
all levels from $T_+$ down to $T_-$, and the final $q$.
Keep repetitions in the two finite lists, denoted by
$\mathcal P_x'$ and $\mathcal P_y'$. Lemma~\ref{lem:growth}
bounds both truncation errors by $C\delta$. Use the same thresholds
for the two lists. We split the difference as
\begin{align}
 &W_z(x;\mathcal P_x')-W_z(y;\mathcal P_y')\notag\\
 &\quad=W_z(x-y;\mathcal P_x')
      + W_z(y;\mathcal P_x')-W_z(y;\mathcal P_y').\label{eq:split}
\end{align}
In the first term on the right, the initial contribution is at most
$2\delta$ in norm. The remaining terms are successive $z$-blocks
of norm at most $6\delta$. Their number is at most
$C(1+\log(R/\delta))\leq CR/\delta$.
By Lemma~\ref{lem:batch} and $M\geq R/2$, their sum has norm at most
$C\delta\log(e/\delta)$.

\smallskip
\noindent\textit{Changing one parity of levels.}
For every $i$ we have
\[
 \big|\,\norm{Q_i x}-\norm{Q_i y}\,\big|\leq3\delta.
\]
Thus, for $t'\geq t+3\delta$,
\begin{equation}\label{eq:interlace}
 \max\{f_x(t'),f_y(t')\}\leq\min\{f_x(t),f_y(t)\}.
\end{equation}
Indeed, any index qualifying for either vector at $t$ qualifies
for both at $t'$. In particular the interval of possible thresholds
at level $4T$ is separated from that at $T$ by at least $2T>3\delta$.
Every list mixing $x$-cuts and $y$-cuts at the retained levels is
therefore ordered.

Change the cuts for $T=4^j$ with $j$ even, then those with $j$ odd.
In either step, condition on the thresholds of the unchanged parity.
For each level $T$ being changed, its neighbors $a=a_T$, $b=b_T$
are now fixed. This includes the deterministic exterior neighbors
$M$ and $q$ when needed. Distinct changed levels have no adjacent
positions in the list. Therefore their changes in
\eqref{eq:transport} add, even if some cut indices coincide.

At a changed level write $m=f_x(t)$ and $n=f_y(t)$.
The change of the two neighboring terms, new minus old, is
\begin{align}
 D_T(t)
 &=U_n Q_a y+U_b Q_n y-U_m Q_a y-U_b Q_m y\notag\\
 &=(U_n-U_m)Q_a y-U_b(P_n-P_m)y .\label{eq:change}
\end{align}
For every such $T$,
\begin{equation}\label{eq:prev}
 \norm{Q_a y}\leq 8T+3\delta .
\end{equation}
This follows from the preceding threshold at $4T$, whichever vector
defined its cut. At $T_+$ it follows from $\norm{Q_M y}\leq3R$.

\smallskip
\noindent\textit{A common integration variable.}
Let $\mathcal J$ be the set of levels being changed in this step.
Conditional on the other parity, the expectation of the sum of
the changes is
\begin{equation}\label{eq:grid}
 \sum_{T\in\mathcal J}\frac1T\int_T^{2T} D_T(t)\,dt
 =
 \int_0^d
 \sum_{T\in\mathcal J}
 \sum_{\substack{k\geq0\\h+kd<T}}
 \frac{D_T(T+h+kd)}{T}\,dh,\qquad d=6\delta .
\end{equation}
Here $k$ runs over integers. The equality simply subdivides each
individual integral into intervals of length $d$, with a possible
shorter last interval. Independence was used on the left to keep
each conditional threshold uniform. On the right, the common
variable $h$ only regroups these integrals.

Fix $h$ in \eqref{eq:grid}. For each pair $(T,k)$ in the sum,
write $m=f_x(T+h+kd)$ and $n=f_y(T+h+kd)$. Discard the pairs
with $m=n$. Each remaining pair determines the nonempty interval
\[
 I_{T,k}=(\min(m,n),\max(m,n)] .
\]
In decreasing order of the sampled thresholds these intervals
are successive. Within one level the thresholds differ by at least
$d$, so this follows from \eqref{eq:interlace}. Between levels it
follows from the separation of the threshold ranges. All intervals
start after rank $M$. Their number $K$ satisfies
\[
 K\leq\sum_{T\in\mathcal J}(1+T/d)\leq CR/\delta.
\]
If $K=0$ the integrand is zero.

\smallskip
\noindent\textit{Two block estimates within a single grouping.}
Apply the grouping of Lemma~\ref{lem:batch} to the whole ordered
list of $K$ intervals. Consider one group of capacity $B$.
It contains at most $B$ intervals, all starting after rank $B$.
For every member of this group let
\[
 v_{T,k}=T^{-1}(U_n-U_m)Q_a y,\qquad
 w_{T,k}=T^{-1}(P_n-P_m)y.
\]
These are, respectively, a $z$-block and an $s$-block on $I_{T,k}$,
with either orientation allowed. Since $a\leq\min(m,n)$,
$(P_n-P_m)y=(P_n-P_m)Q_a y$. By \eqref{eq:prev} and $T\geq20\delta$,
\[
 \max\{\norm{v_{T,k}},\norm{w_{T,k}}\}
 \leq 4(8+3\delta/T)\leq33.
\]
Thus \eqref{eq:block} bounds the norm of the sum of the $v_{T,k}$
in the group by $33A$.

For each $T$ represented in the group, take the sum
\[
 w_T=\sum_{\substack{k:\ (T,k)\ \text{in the group}}} w_{T,k}.
\]
Applying \eqref{eq:block} for $s$ gives $\norm{w_T}\leq33A$.
Let $\ell_T$ be the smallest left endpoint of the intervals used
in this sum. The vector $U_{b_T}w_T$ vanishes on $\G_{\ell_T}$
and is fixed by $U_{b_T}$. It is a $z$-block on $(\ell_T,b_T]$
of norm at most $2\norm{w_T}$. These enlarged intervals are still
successive. In fact, for two changed levels in list order, the
right neighbor of the first is at most the left neighbor of the
second. This remains true when the group contains only part of
a level. Also $\ell_T\geq B$, and there are at most $B$ such
levels. Applying \eqref{eq:block} for $z$ now gives
\[
 \left\|\sum_T U_{b_T}w_T\right\|
 \leq A\max_T\norm{U_{b_T}w_T}\leq66A^2 .
\]
Here the sum runs over the levels represented in the group.
Consequently the contribution of the group to the integrand in
\eqref{eq:grid} has norm at most $33A+66A^2$. Both applications
of the block estimate used the same grouping of intervals.

The number of groups is at most $C(1+\log^+(K/M))$, which is at
most $C\log(e/\delta)$. Integrating over the interval of length
$6\delta$ in \eqref{eq:grid} now gives a bound of
$C\delta\log(e/\delta)$ for the conditional expectation. It is
uniform in the fixed thresholds. Taking expectations and adding
the two parity changes proves the required bound for the last
difference in \eqref{eq:split}.

Combining the estimates gives \eqref{eq:log}. Cauchy's estimate
on $|z-s|=1/4$ gives the assertion about $V_s$.
\end{proof}

\section{The flow on the finite-dimensional spaces}\label{sec:flow}

For $q>L$ work on the relatively open subset
\[
 \mathcal O_q=
 \{(s,u)\in S\times\ell_\infty(\G_q;\R):
                2(1+\norm{E_q^s u})<q\}.
\]
It is important that the first cut is bounded by the chosen chart
rank throughout a trajectory.

\begin{lemma}\label{lem:tangent}
The map $(s,u)\mapsto V_s(E_q^s u)$ is continuous on $\mathcal O_q$.
If $(s,u)\in\mathcal O_q$ and $x=E_q^s u$, then
\begin{equation}\label{eq:tangent}
 Q_q^s V_s(x)=(\partial_s P_q^s)x .
\end{equation}
\end{lemma}

\begin{proof}
Locally one can use a common top level above $3\norm{x}$. Truncate
at a fixed bottom level. At a given $(s,u)$, almost surely
$\lambda(1+\norm{x})$ is not an integer and none of the finitely
many thresholds equals one of $\norm{Q_m^s x}$, $0\leq m\leq q$.
All the retained cut indices are then locally constant for that
realization. For each fixed list, \eqref{eq:transport} and its
$z$-derivative at $z=s$ depend continuously on $(s,u)$ by
analyticity. There are finitely many possible truncated lists.
Dominated convergence proves continuity after averaging. The
uniform derivative estimate for the discarded levels in
Lemma~\ref{lem:growth} gives continuity without truncation.

All terms in \eqref{eq:transport} are fixed by $P_q^z$. Thus
$P_q^z F_{s,z}(x)=F_{s,z}(x)$. Differentiate this identity in $z$
at $z=s$, keeping $s$ and $x$ fixed in the definition of the cuts.
Since $F_{s,s}(x)=x$, the result is \eqref{eq:tangent}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:transport}]
Take $s_0\in S$ and $x_0\in X_{s_0}^\fin$. Write $C_0$ for the
constant in $\norm{V_s(x)}\leq C_0\norm{x}$.
Choose $q$ so large that $P_q^{s_0}x_0=x_0$ and
\begin{equation}\label{eq:large}
 q>\max\{L,2(1+e^{3C_0/2}\norm{x_0})\}.
\end{equation}
Solve the finite-dimensional equation
\begin{equation}\label{eq:ode}
 u'(s)=r_qV_s(E_q^s u(s)),\qquad u(s_0)=r_qx_0 .
\end{equation}
Lemma~\ref{lem:tangent} and Peano's existence theorem give a local
solution in each available time direction. With $x(s)=E_q^s u(s)$
we have, as long as $(s,u(s))\in\mathcal O_q$,
\begin{align*}
 x'(s)
 &= (\partial_s E_q^s)u(s)+E_q^s u'(s)\\
 &= (\partial_s P_q^s)x(s)+P_q^s V_s(x(s))
  = V_s(x(s)).
\end{align*}
In particular Gr\"onwall's inequality gives
\[
 \norm{x(s)}\leq e^{C_0|s-s_0|}\norm{x_0}.
\]
Together with \eqref{eq:large} this keeps the trajectory a positive
distance from the boundary defined by the norm constraint.
The derivative $u'$ stays bounded, so the solution has a limit
at any finite endpoint of its interval of existence. The limit
lies in the chart and Peano's theorem allows continuation. We thus
obtain a solution on all of $S$.

Two lifted solutions $x(s)$ and $y(s)$, possibly constructed in
different charts, can be compared in the common ambient space.
The function $d(s)=\norm{x(s)-y(s)}$ is absolutely continuous, and
by Lemma~\ref{lem:motion} satisfies
\[
 |d'(s)|\leq C d(s)\log(e/d(s))
 \quad\text{for a.e.\ }s\text{ with }0<d(s)\leq1/16 .
\]
On any closed interval where $0<d\leq1/16$ it follows that
\[
 \left|\frac{d}{ds}\log\log(e/d(s))\right|\leq C
 \quad\text{for a.e.\ }s.
\]
Integrating between any two times $s_0,s$ in this interval gives
\begin{equation}\label{eq:osgood}
 d(s)\leq e^{1-\alpha}d(s_0)^\alpha,\qquad
 \alpha=\exp(-3C/2).
\end{equation}
Here the estimate uses $|s-s_0|\leq3/2$. If the distance vanishes
at one time, it cannot become positive on either side. Indeed,
apply \eqref{eq:osgood} on a sufficiently short subinterval
of a component of $\{d>0\}$, keeping one point fixed and letting
the other tend to an endpoint at which $d=0$.
This proves uniqueness, including independence of the chart.
For $d(s_0)$ so small that the right side of \eqref{eq:osgood} is
less than $1/16$, a first exit argument gives \eqref{eq:osgood}
on the whole time interval.

The map $x_0\mapsto x(t)$ takes $X_{s_0}^\fin$ to $X_t^\fin$.
Solving from $t$ back to $s_0$ gives its inverse by uniqueness.
Both maps are uniformly continuous by \eqref{eq:osgood}. They extend
to inverse uniform homeomorphisms of the closures. Equation
\eqref{eq:head} shows that $r_L x(s)$ is constant along every
trajectory, and \eqref{eq:Wgrowth} gives the zero trajectory.
These properties pass to the completions.
\end{proof}

\section{A family of spaces of Bourgain--Delbaen type}\label{sec:family}

We now specify the extensions. We use the method of Bourgain and
Delbaen \cite{BD} and the finite chains of weighted averages in
\cite[Section~5]{AGM}. In the present construction a node without
a predecessor uses one interval. For a node with a predecessor the
number of intervals is determined by the rank of the predecessor.
All the signs in the extension rule are positive. The index set
will be independent of the parameter.

Let $\Delta_0=\G_0=\{o\}$. This coordinate has no age and is
never used as a predecessor. Suppose that the ranks through $q$
have been constructed. The new set $\Delta_{q+1}$ contains one
coordinate for each of the following data, tagged by $q+1$.
All the intervals in the data are nonempty integer intervals.
Write $I<J$ if $\max I<\min J$.

\begin{itemize}
\item A node of age one has no predecessor. It has $n=1$, an
interval $I_1\subseteq[0,q]$ and a coordinate $\eta_1\in\G_q$
with $\rk(\eta_1)\in I_1$.
\item A node with predecessor $\xi\in\G_q\setminus\{o\}$ requires
$\age(\xi)<8$. Put $p=\rk(\xi)$ and $n=(p+1)^2$. Choose
$I_1<\cdots<I_n$ in $[p+1,q]$ and $\eta_i\in\G_q$ with
$\rk(\eta_i)\in I_i$. The new age is $\age(\xi)+1$.
\end{itemize}
We set $\G_{q+1}=\G_q\cup\Delta_{q+1}$. Each rank is finite
and nonempty. If there are too few ranks for a given predecessor,
it gives no data at that stage.

For a new node $\gamma$, write $I_i=[a_i,b_i]$ and put
\begin{equation}\label{eq:extension}
 c_\gamma^z(x)
   = x_\xi+\frac{z}{8n}\sum_{i=1}^n
     \big(x_{\eta_i}-(P_{a_i-1}^z x)_{\eta_i}\big),
 \qquad x\in\ell_\infty(\G_q;\C),
\end{equation}
where $x_\xi$ is interpreted as zero when there is no predecessor.
In \eqref{eq:extension}, $P_{a_i-1}^z x$ at $\eta_i$ means that the
restriction to $\G_{a_i-1}$ is extended up to rank $\rk(\eta_i)$.
This uses only previous stages of the recursion. For $a_i=0$ the
subtracted term is zero. In the notation of the eventual projections,
the parenthesis is $(P_{I_i}^z x)_{\eta_i}$, since $\rk(\eta_i)\leq b_i$.

Extending $x$ from rank $q$ to rank $q+1$ keeps the old coordinates
and puts $c_\gamma^z(x)$ at each new coordinate. Iterating defines
$E_q^z x$ coordinate by coordinate. Restriction followed by
re-extension of an already extended vector at any later rank
does not change it. This proves the compatibility relations in
\eqref{eq:compat} as algebraic identities.

\begin{lemma}\label{lem:ext}
For $|z|\leq2$, the extensions take values in $\ell_\infty(\G;\C)$
and have norms at most two. They are analytic in operator norm on
$\D$ and preserve real vectors for real parameters.
\end{lemma}

\begin{proof}
Induct on the target rank, proving the bound simultaneously for
every starting rank. Suppose we extend data of norm at most one
from rank $k$ and evaluate a new coordinate of rank $q+1>k$.
Write $x$ for the partially extended data. An interval beginning
after $k$ contributes zero by compatibility. For an interval
beginning at $a_i\leq k$, the data on $\G_{a_i-1}$ have norm
at most one. By induction the two terms in its parenthesis in
\eqref{eq:extension} each have modulus at most two.

If there is a predecessor of rank greater than $k$, all the
intervals begin after $k$, so the new value is the predecessor
value, of modulus at most two. Otherwise the predecessor contributes
at most one, and \eqref{eq:extension} gives at most
$1+(2/8)\cdot4=2$. This proves the induction, including the case
without a predecessor.

Each output coordinate is a polynomial in $z$ with linear
functionals as coefficients. On a circle of radius $\rho$ about
$z_0$ contained in $\D$, Cauchy's estimate bounds the norm of the
coefficient of $(z-z_0)^j$ by $2\rho^{-j}$ uniformly in the
coordinate. These coefficients therefore define operators into
$\ell_\infty(\G;\C)$ with the same bound. The Taylor series
converges in operator norm for $|z-z_0|<\rho$ and agrees coordinate
by coordinate with $E_q^z$. Reality on the real axis follows
from the recursion.
\end{proof}

For $\gamma$ of rank $r$ define its coefficient functional by
\[
 d_\gamma^z(x)=x_\gamma-(P_{r-1}^z x)_\gamma .
\]
Thus $\norm{d_\gamma^z}\leq3$ and
$d_\gamma^z P_J^z=\mathbf 1_{\{r\in J\}}d_\gamma^z$ for any
rank interval $J$. If $\gamma\ne o$, list its predecessor chain
in increasing order of rank as $\xi_1,\dots,\xi_a=\gamma$,
where $\xi_1$ has age one and $a\leq8$. Denote the data of
$\xi_j$ by $n_j,I_{j,i},\eta_{j,i}$. Iterating
\eqref{eq:extension} gives, for any ambient vector,
\begin{equation}\label{eq:analysis}
 x_\gamma
 =\sum_{j=1}^a d_{\xi_j}^z(x)
 +\frac z8\sum_{j=1}^a\frac{1}{n_j}
   \sum_{i=1}^{n_j}(P_{I_{j,i}}^z x)_{\eta_{j,i}} .
\end{equation}

\begin{lemma}\label{lem:agmbound}
The family just constructed satisfies \eqref{eq:block} with $A=64$.
\end{lemma}

\begin{proof}
Fix $z$, omit the superscript from the projections, and put
$u=\sum_{i=1}^m u_i$ for successive blocks of norm at most one,
the first starting after rank $m$. We prove by induction on
$\rk(\gamma)$ that
\begin{equation}\label{eq:ind}
 \abs{(P_Ju)_\gamma}\leq64
 \quad\text{for every rank interval }J .
\end{equation}
The assertion holds at rank zero since $u$ vanishes on $\G_m$.
Apply \eqref{eq:analysis} to $P_J u$. Each coefficient functional
is nonzero on at most one of the $u_i$, and its contribution has
modulus at most three. Hence the coefficient sum has modulus at most
$24$.
In the averages the projections become $P_{I_{j,i}\cap J}$.

All nodes of the chain of rank at most $m$ have zero averages.
If there is a first node of rank greater than $m$, each evaluation
in its average is bounded by $64$ by the induction hypothesis,
since all evaluation ranks are strictly less than $\rk(\gamma)$.
For every subsequent node its predecessor has rank greater than
$m$, so $n_j\geq m^2$.

Among $n_j$ successive intervals at most $m$ meet more than one
of the block intervals of $u$. Indeed, each such interval crosses
a distinct boundary between successive blocks. The corresponding
evaluations have modulus at most $4m$, since interval projections
have norm at most four. Each other evaluation has modulus at most
four. Thus the modulus of this average is at most
$4+4m^2/n_j\leq8$. Combining the bounds gives
\[
 24+\frac{2}{8}(64+7\cdot8)=54<64.
\]
This proves \eqref{eq:ind}. Take $J$ containing all block intervals
and then take the supremum over $\gamma$.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:ends}

\begin{proposition}\label{prop:start}
The coefficient map $D:x\mapsto(d_\gamma^0(x))_{\gamma\in\G}$
is a linear isomorphism from $X_0$ onto $c_0(\G)$.
\end{proposition}

\begin{proof}
At $z=0$, a new coordinate of an extension is zero or copies its
predecessor. The extension operators then have norm one.
For any $x\in X_0^\fin$ the coefficient vector has finite support
and, by \eqref{eq:analysis},
\[
 \norm{Dx}_\infty\leq2\norm{x},\qquad
 \norm{x}\leq8\norm{Dx}_\infty .
\]
The root coordinate equals its own coefficient. Given any finitely
supported coefficient vector, take a rank containing its support,
recover the initial coordinates in order by the triangular recurrence
and extend from that rank. This produces the given coefficients.
Taking completions proves the assertion.
\end{proof}

\begin{proposition}\label{prop:end}
The space $X_{3/2}$ contains no isomorphic copy of $c_0$.
\end{proposition}

\begin{proof}
Throughout, projections and coefficients are at $z=3/2$.
Suppose that $T:c_0\to X_{3/2}$ is an isomorphic embedding. After
rescaling, $x_j=T e_j$ satisfy $\norm{x_j}\geq2$. They are weakly
null, and the norms of their finite signed sums are bounded by
$\norm{T}$.

We first produce successive blocks $v_i$ on finite intervals $J_i$,
with at least one unused rank between consecutive intervals, and
coordinates $\eta_i$ of rank in $J_i$ satisfying
\begin{equation}\label{eq:witness}
 (v_i)_{\eta_i}\geq1,\qquad
 \left\|\sum_{i\in F}\varepsilon_i v_i\right\|\leq D
 \quad(F\subset\N\text{ finite},\ \varepsilon_i\in\{-1,1\}),
\end{equation}
where $D=\norm{T}+1$. To do this, choose a left cutoff $a$ beyond
the preceding interval, leaving a gap. As $P_a$ has finite rank,
choose the next $x_j$ so that $\norm{P_a x_j}<2^{-i-2}$.
Choose $b>a$ so that $\norm{Q_b x_j}<2^{-i-2}$. The block
$(P_b-P_a)x_j$ is within $2^{-i-1}$ of $x_j$, so it has a coordinate
of modulus greater than one. Its rank is greater than $a$. Enlarge
the \emph{declared interval} $(a,b]$ to include this coordinate,
without changing the block, and choose its sign to make the value
positive. The block remains fixed by the projection at the enlarged
right endpoint. The sum of the approximation errors is less than
one, which proves \eqref{eq:witness}.

We claim that whenever such a sequence has witnesses of value at
least $c>0$, there is another such sequence with witnesses of value
at least $3c/2$ and the same signed-sum bound $D$.
We describe how to make one new block. Take a fresh $v_i$ and put
an age-one node $\xi_1$ in the first free rank after $J_i$, using
$J_i$ and $\eta_i$ as its data. Once $\xi_j$ has been inserted
at rank $p$, choose $(p+1)^2$ further unused blocks, all beyond
$p$, and insert a node $\xi_{j+1}$ in a free rank after their
intervals. Its predecessor is $\xi_j$ and its data are exactly
these intervals and their witnesses. Continue up to $\xi_8$.
At each step the requested node exists by the rank rule. We may
discard intervening blocks, since only finitely many are used in
each step.

Let $w$ be the sum of all the selected blocks. The ranks of the
eight inserted nodes are outside their block intervals, so
$d_{\xi_j}^{3/2}(w)=0$ for every $j$. For any selected $i$ we
have $P_{J_i}w=v_i$. Formula \eqref{eq:analysis} now gives
\[
 w_{\xi_8}\ \geq\ \frac{3/2}{8}\sum_{j=1}^8 c
     =\frac32c .
\]
Use an interval extending from the first selected interval through
the rank of $\xi_8$ for $w$, with $\xi_8$ as its new witness.
Repeat on a remaining tail, leaving a free rank after this enlarged
interval. The resulting infinite sequence consists of sums of
disjoint finite sets of old blocks. Every signed sum of the new
sequence is a signed sum of the old one and hence has norm at most
$D$. This proves the claim.

After $k$ repetitions, a single block has norm at least $(3/2)^k$
and at most $D$, which is impossible for large $k$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lemmas~\ref{lem:ext} and \ref{lem:agmbound} verify the hypotheses
of Theorem~\ref{thm:transport}. Hence $X_{3/2}\uh X_0\cong c_0$
by Proposition~\ref{prop:start}. Proposition~\ref{prop:end}
excludes every linear copy of $c_0$ in $X_{3/2}$. Separability
follows from the countable union of finite-dimensional ranges.
\end{proof}

\begin{corollary}\label{cor:finite}
Every closed finite-codimensional subspace of $X_{3/2}$ is uniformly
homeomorphic to $c_0$ and hence to $X_{3/2}$.
\end{corollary}

\begin{proof}
For codimension $k\geq1$ choose $L$ with $|\G_L|\geq k$ and
choose $k$ distinct coordinates in $\G_L$. Their common kernel in
each $X_s$ has codimension $k$, since $r_L E_L^s=\id$.
Theorem~\ref{thm:transport} maps the common kernel at $s=0$ onto
that at $s=3/2$. The kernel at zero is isomorphic to $c_0$.
Indeed, in any Banach space two closed subspaces of the same finite
codimension are linearly isomorphic. Their intersection is complemented
in both, and the two finite-dimensional complements have the same
dimension. Apply this fact first in $c_0$, using a coordinate
subspace of codimension $k$, and then in $X_{3/2}$.
\end{proof}

\begin{remark}
This last conclusion uses preservation of a fixed initial segment.
It does not settle the uniform hyperplane problem for arbitrary
infinite-dimensional Banach spaces \cite[Chapter~12, Open Problem~6]{Fabian}.
\end{remark}

\begin{remark}
Theorem~\ref{thm:main} also gives a negative answer to the uniform
invariance question for $\mathsf T_\infty$ in \cite[Problem~6.8]{CFL}
and \cite[Problem~18]{BL}.
Indeed, for separable spaces membership in $\mathsf T_\infty$ is
equivalent to linear isomorphism to a subspace of $c_0$
\cite[proof of Theorem~5.8]{CFL}. Every infinite-dimensional closed
subspace of $c_0$ contains a copy of $c_0$, as is seen by successively
choosing unit vectors vanishing on longer initial segments and
approximating them, with summable errors of total less than $1/4$,
by disjoint finitely supported vectors. Thus $X_{3/2}$ fails this
membership, whereas $c_0$ has it.

The same example answers both coarse-Lipschitz questions in
\cite[Problems~17 and~18]{BL} in the negative. Indeed, given a
uniformly continuous map $f$ between Banach spaces, choose $\rho>0$
such that distances at most $\rho$ are mapped to distances at most
one. Subdividing the segment from $x$ to $y$ into pieces of length
at most $\rho$ gives
$\norm{f(x)-f(y)}\leq 1+\norm{x-y}/\rho$.
Apply this to the uniform homeomorphism and its inverse.
\end{remark}

\section*{Acknowledgments}

The original draft was generated exclusively by GPT-Astra 6.3
in response to a request to solve Open Problem~7 in Chapter~12 of \cite{Fabian}.
The manuscript has so far undergone almost no human revision, and
the arguments have not been subjected to systematic independent
verification.


\begin{thebibliography}{99}

\bibitem{AGM}
S.~A. Argyros, I. Gasparis and P. Motakis,
\emph{On the structure of separable $\mathcal L_\infty$-spaces},
Mathematika \textbf{62} (2016), no.~3, 685--700.
\href{https://doi.org/10.1112/S0025579315000492}{doi:10.1112/\allowbreak S0025579315000492}.
\href{https://arxiv.org/abs/1504.08223}{arXiv:1504.08223}.

\bibitem{BL}
F.~P. Baudier and G. Lancien,
\emph{Asymptotic and nonlinear geometries of Banach spaces and their
interactions}, Cours Sp\'ecialis\'es, vol.~33,
Soci\'et\'e Math\'ematique de France, 2026.
Problem numbers refer to \href{https://arxiv.org/abs/2512.00817v1}{arXiv:2512.00817v1},
p.~197.

\bibitem{BD}
J. Bourgain and F. Delbaen,
\emph{A class of special $\mathcal L_\infty$ spaces},
Acta Math. \textbf{145} (1980), 155--176.
\href{https://doi.org/10.1007/BF02414188}{doi:10.1007/BF02414188}.

\bibitem{Causey}
R.~M. Causey, \emph{Concerning summable Szlenk index},
Glasg. Math. J. \textbf{62} (2020), no.~1, 59--73.
\href{https://doi.org/10.1017/S0017089518000526}{doi:10.1017/\allowbreak S0017089518000526}.
\href{https://arxiv.org/abs/1707.08170}{arXiv:1707.08170}.

\bibitem{CFL}
R.~M. Causey, A. Fovelle and G. Lancien,
\emph{Asymptotic smoothness in Banach spaces, three-space
properties and applications},
Trans. Amer. Math. Soc. \textbf{376} (2023), no.~3, 1895--1928.
\href{https://doi.org/10.1090/tran/8818}{doi:10.1090/tran/8818}.
\href{https://arxiv.org/abs/2110.06710}{arXiv:2110.06710}.

\bibitem{Fabian}
M. Fabian, P. Habala, P. H\'ajek, V. Montesinos and V. Zizler,
\emph{Banach Space Theory: The Basis for Linear and Nonlinear Analysis},
CMS Books in Mathematics, Springer, New York, 2011,
Chapter~12, Open Problems~6 and~7, pp.~560--561.
\href{https://doi.org/10.1007/978-1-4419-7515-7}{doi:10.1007/\allowbreak 978-1-4419-7515-7}.

\bibitem{GKL00}
G. Godefroy, N.~J. Kalton and G. Lancien,
\emph{Subspaces of $c_0(\N)$ and Lipschitz isomorphisms},
Geom. Funct. Anal. \textbf{10} (2000), no.~4, 798--820.
\href{https://doi.org/10.1007/PL00001638}{doi:10.1007/PL00001638}.
\href{https://arxiv.org/abs/math/9911016}{arXiv:math/9911016}.

\bibitem{GKL01}
G. Godefroy, N.~J. Kalton and G. Lancien,
\emph{Szlenk indices and uniform homeomorphisms},
Trans. Amer. Math. Soc. \textbf{353} (2001), no.~10, 3895--3918.
\href{https://doi.org/10.1090/S0002-9947-01-02825-2}{doi:10.1090/\allowbreak S0002-9947-01-02825-2}.
\href{https://arxiv.org/abs/math/9911017}{arXiv:math/9911017}.

\bibitem{JLS}
W.~B. Johnson, J. Lindenstrauss and G. Schechtman,
\emph{Banach spaces determined by their uniform structures},
Geom. Funct. Anal. \textbf{6} (1996), no.~3, 430--470.
\href{https://doi.org/10.1007/BF02249259}{doi:10.1007/BF02249259}.
\href{https://arxiv.org/abs/math/9701203}{arXiv:math/9701203}.

\end{thebibliography}
\end{document}